\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{enumitem}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{xurl}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbf Q}\newcommand{\R}{\mathbf R}
\newcommand{\CH}{\mathrm{CH}}\newcommand{\NS}{\mathrm{NS}}
\newcommand{\End}{\operatorname{End}}\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\pr}{\operatorname{pr}}\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\cl}{\operatorname{cl}}\newcommand{\id}{\mathrm{id}}
\hypersetup{pdftitle={Grothendieck's signed primitive incidence divisor on an odd-dimensional abelian variety is ample in characteristic zero, and in characteristic p its ampleness is equivalent to the numerical Hodge standard conjecture for abelian varieties},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max}}
\title{Grothendieck's signed primitive incidence divisor on an odd-dimensional abelian variety is ample in characteristic zero, and in characteristic $p$ its ampleness is equivalent to the numerical Hodge standard conjecture for abelian varieties}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max}
\date{December 2026}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\Ga}{\mathbf G_a}
\newcommand{\CHalg}{\operatorname{CH}_{\mathrm{alg}}}
\newcommand{\Ab}{\operatorname{Ab}}

\newcommand{\Sp}{\operatorname{Sp}}

\begin{document}\maketitle
\begin{abstract}
In a letter of 12 August 1964 Grothendieck proposed to intersect two copies of a family of middle-dimensional cycles, push the intersection down to the parameter variety, and ask whether the resulting divisor, after passage to the primitive part, is a polarization. Let $A$ be an abelian variety of odd dimension $2m-1$ with an ample class $h$, and let $z$ be a family of codimension-$m$ cycles on $A$, parametrized by an abelian variety $T$, whose class lies in $H^1(T)\otimes H^{2m-1}(A)_{\mathrm{prim}}$. In characteristic zero, and in characteristic $p$ under the Hodge standard conjecture for abelian varieties (which Milne deduced from the Hodge conjecture for CM abelian varieties), the signed incidence class $L_z=(-1)^m\Delta_T^*d_z/2$ is nef, it is pulled back from an ample class on the quotient of $T$ by an explicit radical, and it is ample when its homomorphism is an isogeny. In particular the signed incidence class polarizes the primitive middle incidence quotient of $A$. Conversely, in characteristic $p$, ampleness for families with one elliptic parameter implies the numerical Hodge standard conjecture for all abelian varieties. Integral incidence behaves differently: for the generic hyperelliptic Jacobian of genus three in every odd characteristic, no isomorphism from the second algebraic representative to its dual reproduces the incidence of all integral families; in every characteristic there are ordinary abelian threefolds whose second algebraic representative is not isomorphic to its dual; and for a very general complex abelian threefold of type $(1,e,f)$ we compute the integral incidence form and the degree of every isogeny to the dual.
\end{abstract}
\section{A polarization from intersections}
In a letter of 12 August 1964, Grothendieck
proposed to intersect two copies of a family of cycles, push the
intersection down to the pair of parameters, and ask whether the
resulting divisor defines a polarization \cite[cote 44, scans 002,
008--009]{inc-archive}. Its being symmetric is formal. Its
being positive is a sign assertion about intersection numbers. The
qualification concerning the primitive decomposition in the margin of
the letter is essential: positive and negative directions can occur
together before that decomposition.

We write $\CH^r(-)_\Q$ for rational combinations of codimension-$r$
cycles modulo rational equivalence. A divisor acts in cohomology
by cup product with its first Chern class. Let~$k$ be algebraically closed, $X/k$ smooth, projective and connected
of dimension $2m-1$, $m\ge1$, and $h$ an ample rational divisor class.
Fix a prime $\ell$ invertible in $k$. We write $H^i$ for rational
$\ell$-adic cohomology and suppress twists in intersection formulas.
Write $P_h^{2m-1}(X)=\ker(h:H^{2m-1}(X)\to H^{2m+1}(X)(1))$.
A \emph{mixed primitive family} on an abelian variety $T$ means
a cycle $z\in\CH^m(T\times X)_\Q$ with
\[
 \cl(z)\in H^1(T)\otimes P_h^{2m-1}(X)(m).
\]
This is a condition on its cycle class, not a claim about vanishing
in the Chow group. Numerical equivalence identifies cycles whose
intersections against every cycle of complementary dimension have
the same degree; $N^r$ denotes the resulting rational space in
codimension $r$.

On $T\times T\times X$ the maps $p_{ij}$ keep the two indicated
factors. The divisor $(p_{12})_*(p_{13}^*z\cdot p_{23}^*z)$ on
$T\times T$ becomes a \emph{mixed divisor} $d_z$ after we subtract
the pullbacks of its restrictions to the two axes through the origin.
A mixed divisor defines a map $u(d_z):T\to T^\vee$ by restricting
to one factor while the point of the other varies. This map is
symmetric because interchanging the two copies of $T$ preserves
the intersection. Write $\Delta_T$ for the diagonal and put
\begin{equation}\label{eq-inc-signed}
  L_z=\tfrac{(-1)^m}{2}\,\Delta_T^*d_z\quad\text{in }\NS(T)_\Q.
\end{equation}
Here $\NS$ means divisors modulo algebraic equivalence. A rational
class is ample if a positive integral multiple is represented by an
ample line bundle. We use $\phi_L(x)=t_x^*L\otimes L^{-1}$, with
$t_x$ translation by $x$. An isogeny is a surjective homomorphism
with finite kernel; a rational isogeny becomes one after clearing
a positive denominator.

\begin{mainthm}[The factor test and primitive incidence]\label{thm-inc-factor}
Suppose $u(d_z)$ is a rational isogeny. Let
$\prod_{j=1}^s U_j\to T$ be an isogeny, where each $U_j$ is abelian of
positive dimension $d_j$ and carries an ample rational class $\theta_j$.
The factors may repeat. On $U_j\times X$ put $H_j=\theta_j+h$, with
pullbacks understood. Suppose that for each $j$,
\begin{equation}\label{eq-inc-local}
 v\in N^m(U_j\times X),\ H_j^{d_j}v=0
 \quad\Longrightarrow\quad
     (-1)^m\deg(v^2H_j^{d_j-1})\ge0.
\end{equation}
Then $L_z$ is ample. For $T=0$ the conclusion has the usual meaning on a point.

In particular, if $X=A$ is abelian of dimension
$2m-1$, in characteristic zero or under hypothesis (HSA) of Section~\ref{sec-inc-hyp} in characteristic $p>0$, $L_z$ is ample for every mixed primitive
family with $u(d_z)$ a rational isogeny. Let $P^m(A)$ be Saito's
abelian quotient of algebraically trivial cycles detected by
divisor-valued correspondences, and $e_h$ the algebraic projector onto
$P_h^{2m-1}(A)$, zero in other degrees. On the abelian summand
$B=\operatorname{im}(e_h:P^m(A)\to P^m(A))$ up to isogeny, a
normalized rational family inducing its inclusion defines a
nondegenerate primitive incidence divisor. Its class
\eqref{eq-inc-signed} is a rational polarization.
\end{mainthm}

\begin{mainthm}[The radical of a primitive family]\label{thm-inc-radical}
Let $A/k$ be an abelian variety of dimension $2m-1$ over an algebraically closed field, and let $T,z,h$ satisfy the mixed primitive condition above with $X=A$. Assume $\operatorname{char}k=0$ or (HSA). No nondegeneracy of $d_z$ is needed. The signed line class $L_z$ is nef. Let $K=(\ker\phi_{L_z})^0_{\rm red}$, taking any integral positive multiple in defining the kernel's connected reduced subgroup. Then $L_z$ is the rational pullback of an ample class on $T/K$. For every homomorphism of abelian varieties $f:U\to T$,
\[
              \cl((f\times 1)^*z)=0 \quad\Longleftrightarrow\quad f(U)\subset K.
\]
\end{mainthm}
Thus the varieties whose intersection signs one must know can be
smaller than $T\times X$. Their role extends beyond testing the
restriction of $L_z$ to each coordinate subvariety: the hypotheses
test every homomorphism out of each $U_j$. A symmetric matrix with diagonal entries $1$ and
off-diagonal entries $2$ is positive on each coordinate vector
but negative on $(1,-1)$. On a product of two copies of an elliptic
curve the antidiagonal homomorphism detects precisely such a defect.
In the abelian application these signs are the Hodge standard inequalities for abelian varieties (Section~\ref{sec-inc-hyp}); the factor test itself assumes no identification of numerical and
homological equivalence.

\begin{mainthm}[One elliptic parameter characterizes the numerical conjecture]\label{thm-inc-elliptic}
Fix an algebraically closed field $k$ of characteristic $p>0$,
a prime $\ell\ne p$ and an elliptic curve $E/k$. The following
assertions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every abelian variety $A/k$ of dimension $n$, every ample
rational $h$ and every $0\le r\le n/2$, the quadratic form
\[
 q_{A,h,r}(v)=(-1)^r\deg(v^2h^{n-2r})
\]
is positive definite on
$\ker(h^{n-2r+1}:N^r(A)\to N^{n-r+1}(A))$.
\item For every odd-dimensional abelian $X/k$, every ample rational
$h$, every abelian $T/k$, and every mixed primitive family $z$ with
$u(d_z)$ a rational isogeny, $L_z$ is ample.
\item The assertion in \textup{(ii)} holds with $T=E$.
\end{enumerate}
Consequently \textup{(ii)} for one coefficient prime implies
\textup{(ii)} for every coefficient prime invertible in $k$.
\end{mainthm}

This is an equivalence over a single ground field. The spatial
abelian variety must be allowed to vary in dimension: a numerical
test on an $n$-fold in codimension $r$ will use a spatial variety
of dimension $2(n-r)+1$. Theorem~\ref{thm-inc-elliptic} assumes
neither the CM Hodge conjecture nor numerical--homological equality.

\subsection{An obstruction to integral incidence duality}
The second part of the paper gives explicit obstructions to replacing incidence duality up to isogeny by an isomorphism with the same integral normalization.

For divisors on a curve, intersection of families recovers the canonical principal polarization of its Jacobian. In higher codimension, an algebraic representative still converts families of algebraically trivial cycles into homomorphisms of abelian varieties. Requiring their intersection divisors to come from one isomorphism to the dual is an additional condition. Our example shows that this condition fails even for the codimension-two representative of a smooth projective abelian threefold.

\subsection{The incidence condition}
For a smooth projective variety $X$ over an algebraically closed field, write $\CH^i(X)$ for the Chow group with integral coefficients and $\CHalg^i(X)$ for its subgroup of algebraically trivial classes. An algebraic representative is an abelian variety $\Ab^i(X)$ with a universal regular homomorphism
\[
\phi_X^i:\CHalg^i(X)\longrightarrow\Ab^i(X)(k).
\]
Regularity means that composition with an algebraic family is a morphism on its smooth parameter space. Universality is among such regular homomorphisms to abelian varieties. In codimension two the representative exists; over a perfect ground field it has a compatible ground-field model, and formation commutes with separable extension \cite[Definitions~1.3 and~1.7--1.8; Theorems~5.10 and~6.1]{ACMVRegularIntegral}.

Let now $X$ have dimension three, and let $T$ be an abelian variety. A \emph{normalized integral family} is a class $Z\in\CH^2(T\times X)$ with $Z_0=0$ in $\CH^2(X)$. Its fibers are algebraically trivial, and it induces a homomorphism
\[
u_Z:T\longrightarrow\Ab^2(X),\qquad t\longmapsto\phi_X^2(Z_t).
\]
On $T\times T\times X$, let $q_1,q_2$ project to the first and second copies of $T\times X$, and let $p$ project to $T\times T$. The incidence divisor class is
\begin{equation}\label{eq-integral-incidence}
                 D_Z=p_*(q_1^*Z\cdot q_2^*Z)\in\CH^1(T\times T).
\end{equation}
Modulo divisor classes pulled back from either factor, it defines a homomorphism
\[
                  I_Z:T\longrightarrow T^\vee=\Pic^0(T).
\]
Our convention sends $t$ to the difference between the restrictions of $D_Z$ to $\{t\}\times T$ and $\{0\}\times T$. For a divisor $\Theta$ on an abelian variety, we use $\lambda_\Theta(t)=t_t^*\mathcal O(\Theta)\otimes\mathcal O(\Theta)^{-1}$.

We use Beauville's formulation of Murre's incidence correspondences \cite[Definitions~3.4.1--3.4.2, p.~347]{BeauvilleIntegral}. We ask for an isomorphism $\rho:\Ab^2(X)\to\Ab^2(X)^\vee$ such that
\begin{equation}\label{eq-integral-compatibility}
                         I_Z=u_Z^\vee\rho u_Z
\end{equation}
for \emph{every} normalized integral family on an abelian parameter variety. No scalar multiple of $D_Z$ is substituted in this identity. We do not require $\rho$ to be a polarization.

Let $p$ be an odd prime and let $a_0,\ldots,a_6$ be algebraically independent over $\F_p$, and put
\[
 F=\F_p(a_0,\ldots,a_6),\qquad K=F^{\mathrm{perf}},\qquad k=\overline K.
\]
Here $F^{\mathrm{perf}}$ is the union of the fields obtained by adjoining all $p^m$th roots of elements of $F$. Let $C/K$ be the smooth projective model of
\begin{equation}\label{eq-integral-curve}
                      y^2=x^7+a_6x^6+\cdots+a_0,
\end{equation}
let $A=\operatorname{Jac}(C)$, and let $B=\Ab^2(A/K)$ be its second algebraic representative over $K$. The curve has genus three and a $K$-rational point $\infty$ above infinity. Since $K$ is perfect, $B_k$ is the algebraic representative of $A_k$ by the cited separable base-change theorem.

\begin{mainthm}[Failure of integral incidence autoduality]\label{thm-integral-incidence}
For the curve and fields just defined, there is no isomorphism of abelian varieties
\[
                            \rho:B_k\longrightarrow B_k^\vee
\]
such that \eqref{eq-integral-compatibility} holds for every abelian variety $T/k$ and every normalized integral family $Z\in\CH^2(T\times A_k)$.
\end{mainthm}

The theorem excludes a compatible isomorphism even after extending to the algebraic closure. Its obstruction is nevertheless arithmetic: one particular family is defined over $K$, and the kernel forced on its family map would have to be $K$-defined. An arbitrary geometric isogeny between abelian varieties is not required to satisfy that restriction. The stronger failure of abstract autoduality on ordinary threefolds of polarization type $(1,1,d)$ is established in Theorem~\ref{thm-incidence-prescribed-degree}.

\subsection{Incidence and the standard conjectures}\label{sec-inc-hyp}
Saito constructed the abelian variety defined by incidence tests and proved the complementary isogeny theorem \cite[Theorem 3.6, Proposition 4.4 and Corollary 4.5]{inc-saito}. K\"unnemann constructed Chow projectors for the Lefschetz decomposition \cite[Theorems 5.1--5.2 and Corollary 5.3]{inc-ku}. In positive characteristic $p$ the abelian case of Theorem~\ref{thm-inc-factor}, Theorem~\ref{thm-inc-radical} and Lemma~\ref{lem-inc-curve} use the following hypothesis.
\begin{itemize}
\item[(HSA)] For every abelian variety over an algebraically closed field of characteristic $p$, numerical and $\ell$-adic homological equivalence coincide for every prime $\ell\ne p$, and the Hodge standard conjecture holds for every ample class.
\end{itemize}
Milne proved that (HSA) follows from the Hodge conjecture for complex abelian varieties of CM type \cite[Theorem~3.3]{inc-milne}; his notes \cite{inc-add} expand the proof of Theorem~2.1 there and correct the choice of auxiliary CM fields in the argument of his 1999 paper on which it rests. The Hodge conjecture for CM abelian varieties is proved by OpenAI \cite[Theorem~1.1]{inc-cm}, whose Corollary~8.4 states (HSA), and by van Hoften and Sempliner \cite[Theorem~I and \S1.1.2]{inc-vhs}; see also Milne's account \cite{MilneReport2026}. These proofs are recent, and the results that use (HSA) name it in their statements. In characteristic zero the corresponding statements are known: numerical and homological equivalence coincide on abelian varieties by Lieberman's theorem \cite[Remark~3.10, p.~380]{gh-kleiman68}, and the Hodge--Riemann bilinear relations give the Hodge standard inequalities. No other result of this paper uses (HSA) or these characteristic-zero statements; in particular Theorem~\ref{thm-inc-elliptic} does not.

Theorem~\ref{thm-integral-incidence} extends our characteristic-five theorem \cite[Theorem~A]{inc-integral} to every odd characteristic by the same argument. The new input is an ordinary smooth hyperelliptic curve of genus three in every odd characteristic, due to Achter, Glass and Pries \cite[Corollary~1.1(ii)]{inc-agp}. Since the statements of \cite{inc-integral} concern characteristic five, Sections~\ref{sec-integral-dimension}--\ref{sec-integral-proof} give the argument in full.
\section{Proof overview}
The first task is to pass from an inequality about cycles to a
statement about an ample divisor. Pull the family back by an arbitrary
map from one parameter factor. Its class is primitive for the product
polarization, and its signed square is twice an intersection degree
of the desired divisor. The divisor--trace formula converts this to
a nonnegative trace. Adding the traces for all factors tests every
column of an arbitrary endomorphism of the product, including its
off-diagonal entries. Rosati positivity now makes multiplication by
the symmetric endomorphism of the divisor positive semidefinite.
The incidence isogeny rules out the zero eigenvalue. We explain
directly why strictly positive eigenvalues give an ample class.

For the canonical family, one must first show that projecting to
primitive cohomology has not destroyed nondegeneracy. The primitive
projector is self-transpose. Applied to Saito's duality it separates
two orthogonal isogeny summands. This proves nondegeneracy on the
one we need. In characteristic zero the Hodge--Riemann relations, and in characteristic $p$ hypothesis (HSA), supply the intersection inequalities. For the integral obstruction, an ordinary specialization bounds the dimension of the representative, and translating the Abel curve forces an impossible Galois-stable subgroup of its Jacobian.

For the converse, first lift a numerical primitive class by an
algebraic projector, so its chosen representative is primitive in
cohomology as well. Add elliptic factors to move it into the middle
degree. An alternating sum makes multiplication by the product
polarization telescope to zero. Tensoring with the Poincar\'e divisor
of $E$ turns its square into the degree of the incidence line bundle
on $E$. A negative square produces a nondegenerate line bundle of the
wrong sign. The remaining possibility of an isotropic nonzero
class is excluded by the nondegenerate numerical intersection pairing.

\section{From mixed cycles to ample divisors}
We first keep $X$ arbitrary and use only the inequalities
\eqref{eq-inc-local}. All endomorphisms and Hom spaces carrying a
superscript $0$ have rational coefficients.

\begin{lemma}[The diagonal and the factor inequality]\label{lem-inc-diagonal}
For a symmetric mixed divisor $d$ on $T\times T$ one has
$\phi_{\Delta_T^*d/2}=u(d)$. For $z$ and the inequalities as in
Theorem~\ref{thm-inc-factor} and every morphism of abelian varieties
$f:U_j\to T$ preserving the origin,
\[
 2\deg(f^*L_z\,\theta_j^{d_j-1})
 =(-1)^m\deg\bigl(z_f^2 H_j^{d_j-1}\bigr)\ge0,
 \qquad z_f=(f\times1)^*z .
\]
\end{lemma}
\begin{proof}
The mixed divisor is a biextension: adding two arguments in either
variable adds the corresponding line bundles, up to constant lines.
This is the square theorem and the defining property of the
Poincar\'e bundle \cite[I, \S\S5, 8, 11]{inc-av}.
Translate both variables of the diagonal by $x$. Besides the original
restriction, the two cross terms represent $u(d)(x)$ and
$u(d)^\vee(x)$; the remaining constant line has no effect in
$\Pic^0(T)$. Thus $\phi_{\Delta^*d}=u(d)+u(d)^\vee=2u(d)$.

Write $d_j=b$ in this calculation. The pullback of $[z]$ has
parameter degree one and is killed by $h$ in the other variable.
Every term of $(\theta_j+h)^b[z_f]$ containing $h$ therefore
vanishes, and the remaining term has parameter degree $2b+1$.
So $H_j^b z_f$ is homologically zero and hence numerically zero.
The same argument removes every $h$ term from
$[z_f]^2H_j^{b-1}$. Pulling the incidence construction to the
diagonal over $U_j$ gives $(\pr_{U_j})_*[z_f]^2$ by the
projection formula and base change for the product projection.
The two discarded axis classes have zero cohomology, since the
unmodified incidence class has bidegree $(1,1)$.
This proves the equality; apply \eqref{eq-inc-local} to the
numerical class of $z_f$ for the inequality.
\end{proof}

\begin{lemma}[A positive symmetric operator gives an ample divisor]\label{lem-inc-rosati}
Let $S$ be an abelian variety of positive dimension $b$ and $\theta$
an ample rational class. Put $\lambda=\phi_\theta$ and let $\dagger$
denote its Rosati involution, $x^\dagger=\lambda^{-1}x^\vee\lambda$.
For a divisor $D\in\NS(S)_\Q$ set $a=\lambda^{-1}\phi_D$. If $a$
is invertible and
$\Tr(x^\dagger a x)\ge0$ for every $x\in\End^0(S)$, then $D$ is ample.
Here $\Tr$ is the trace on the rational $\ell$-adic Tate module.
\end{lemma}
\begin{proof}
The map $D\mapsto a$ identifies $\NS(S)_\Q$ with the
Rosati-symmetric part of $\End^0(S)$; under this identification
$x^*D$ corresponds to $x^\dagger a x$. The trace is rational by \cite[I, Prop.~10.20]{inc-av}, and
$(x,y)\mapsto\Tr(x^\dagger y)$ is a positive definite real inner
product after extending scalars \cite[I, Prop.~14.2 and Thm.~14.3]{inc-av}.
Indeed rational positivity implies real semidefiniteness by density,
and the kernel of a rational matrix has a rational basis.
Left multiplication by $a$ is self-adjoint for this inner product.
The hypothesis extends by continuity to real $x$, so the eigenvalues
are nonnegative and, by invertibility, strictly positive.

Here is a way to finish using only pullbacks of ample bundles.
The minimal polynomial of $a$ equals that of its left multiplication
(evaluate at $1$). It thus has distinct real roots $t_1,\ldots,t_c>0$.
Evaluation at the roots identifies $\Q[a]\otimes\R$ with $\R^c$.
Choose $c$ rational polynomials $b_i$ such that the evaluation
vectors $(b_i(t_j))_j$ approximate the coordinate vectors of
$\R^c$, with every entry nonzero. Such a choice exists by
interpolation, a small perturbation, and density of rational
coefficients. Then $b_i(a)$ is an invertible rational endomorphism.
The matrix of squared evaluation vectors is as close to the identity
as desired. For sufficiently close approximations, the solution to
\[
       a=\sum_{i=1}^c s_i b_i(a)^2
\]
has all $s_i>0$: its limiting solution is $(t_1,\ldots,t_c)$.
The $b_i(a)^2$ form a rational basis of $\Q[a]$, so the $s_i$ are
rational. Each $b_i(a)$ is Rosati-symmetric and its square corresponds
to $b_i(a)^*\theta$. A common denominator turns such a map into an
isogeny, whose pullback of an ample class is ample; the rational
pullback divides by the square of that denominator. Hence $D$ is a
positive rational sum of ample classes and is ample.
\end{proof}

\begin{proof}[Proof of the factor implication in Theorem~\ref{thm-inc-factor}]
Write $p:C=\prod U_j\to T$ for the isogeny, $D=p^*L_z$,
$\Theta=\sum_j\pr_j^*\theta_j$ and $a=\phi_\Theta^{-1}\phi_D$.
By Lemma~\ref{lem-inc-diagonal}, $a$ is invertible. Write $i_j$ for
the factor inclusion. For an origin-preserving $b:U_j\to C$ set
$b^\dagger=\phi_{\theta_j}^{-1} b^\vee\phi_\Theta$. We claim
\begin{equation}\label{eq-inc-trace}
 \Tr_{U_j}(b^\dagger a b)
 =\frac{2d_j}{\deg(\theta_j^{d_j})}
          \deg(b^*D\,\theta_j^{d_j-1})\ge0 .
\end{equation}
For any rational divisor $M$ on $U_j$, the degree formula for an
isogeny and abelian Riemann--Roch \cite[I, Prop.~10.20 and
Thm.~11.1(a),(b)]{inc-av} give the polynomial identity
\[
 \det(1+t\phi_{\theta_j}^{-1}\phi_M)
  =\left(\frac{\deg((\theta_j+tM)^{d_j})}
                   {\deg(\theta_j^{d_j})}\right)^2 .
\]
It suffices to check it at infinitely many rational $t$ for which
$\theta_j+tM$ is ample, clearing denominators on both sides.
Compare linear terms and put $M=b^*D$. This proves the equality
in \eqref{eq-inc-trace}; its sign is Lemma~\ref{lem-inc-diagonal}
for $f=pb$. Homogeneity extends it to $b\in\Hom^0(U_j,C)$.

For $x\in\End^0(C)$ the product polarization makes the projection
to $U_j$ adjoint to $i_j$. The trace of the whole matrix is the sum
of its diagonal-block traces, so
\[
 \Tr_C(x^\dagger a x)
    =\sum_j\Tr_{U_j}\bigl((xi_j)^\dagger a(xi_j)\bigr)\ge0 .
\]
This includes arbitrary maps between isogenous factors. If $C$ has
positive dimension, Lemma~\ref{lem-inc-rosati} shows $D$ ample.
Ampleness descends along the finite surjection $p$
\cite[Tag 0B5V]{inc-stacks}; over a point
every line bundle is ample. This proves the first implication.
\end{proof}
\section{The primitive incidence summand}
We identify the divisor that Theorem~\ref{thm-inc-factor} polarizes
on an abelian spatial variety. For a smooth projective $V$ let $A^r(V)$
be its algebraically trivial codimension-$r$ cycles modulo rational
equivalence. For every smooth projective $S$ a correspondence
$V\rightsquigarrow S$ of codimension $\dim V-r+1$ sends $A^r(V)$
to $\Pic^0(S)$. Their common kernel is $K^r(V)$.
Saito's theorem \cite[Thm.~3.6(i),(iii)]{inc-saito} identifies
$A^r(V)/K^r(V)$ with the geometric points of an abelian variety
$P^r(V)$, functorial for correspondences. A family $Z$ on
$T\times V$, with $T$ abelian, induces a homomorphism
$y:T\to P^r(V)$ by differences $Z_t-Z_0$. For rational cycles
we clear denominators and work with rational homomorphisms.
Tensoring the group of geometric points with $\Q$ instead would lose
all points over $\overline{\mathbf F}_p$.

\begin{proposition}[Normalization and the primitive block]\label{prop-inc-block}
Let $A,h$ be as in the abelian part of Theorem~\ref{thm-inc-factor}
and put $P=P^m(A)$. Its normalized middle incidence duality is a
symmetric rational isogeny $\rho:P\to P^\vee$. For a family inducing
$y:T\to P$ the mixed self-incidence map is $y^\vee\rho y$.
The middle primitive projector induces an idempotent $e$ of $P$;
its image $i:B\to P$ has a normalized mixed primitive family
$z_B$ with incidence isogeny $i^\vee\rho i$. These assertions use
no positivity conjecture.
\end{proposition}
\begin{proof}
Saito's positive integer $k_m$ and cycle $U$ on $P\times A$ have
$[U]=k_m\id_P$, where brackets denote the induced map of incidence
quotients \cite[\S4.1]{inc-saito}. Write $W=U/k_m$ and
$\rho=[{}^t W]$. Saito's raw duality map $\lambda=[{}^t U]$ is an
isogeny by \cite[\S4.2, Prop.~4.4]{inc-saito}, so
$\rho=\lambda/k_m$ is a rational isogeny. For families
$Y:S\rightsquigarrow A$ and $Z:R\rightsquigarrow A$ denote the map
of their mixed divisor by $I(Y,Z):S\to R^\vee$. Composition gives
\[
 I(Y,Z)=[{}^t Z]\,[Y],\qquad I(Y,Z)^\vee= I(Z,Y).
\]
Indeed the first family followed by the transpose of the second is
the intersection of their pullbacks followed by pushforward; removing
axis classes leaves the same homomorphism. Exchanging factors
transposes the mixed divisor. Thus $I(W,W)=\rho=\rho^\vee$.
If $[Y]=y$, then $I(Y,W)=\rho y$ and $I(W,Y)=[{}^tY]=y^\vee\rho$.
Hence $I(Y,Y)=y^\vee\rho y$. Before normalization one has
$I(U,U)=k_m\lambda=k_m^2\rho$.

Choose a symmetric representative of $h$: replacing a rational
representative $D$ by $(D+[-1]^*D)/2$ preserves its N\'eron--Severi
class. K\"unnemann's Theorem~5.1 gives a rational Chow idempotent
$e_h$ onto the primitive middle motive, zero on the other summands;
the proof of Corollary~5.3 gives \({}^t e_h=e_h\) in Chow
\cite[p.~96]{inc-ku}. On realization its image is
$P_h^{2m-1}(A)$, orthogonal to $hH^{2m-3}(A)$ by the projection
formula. When $m=1$ the negative-degree group is zero. Any other
correspondence with the same relevant odd action induces the same
map on $P$: compose the difference with $W$ and then with
\({}^tW\). The resulting divisor has zero mixed cohomology, so its
map on the Tate module is zero and its rational homomorphism is zero.
Since $\rho$ is an isogeny this kills the difference on $P$.

Functoriality gives $e=[e_h]$ with $e^2=e$. Applying the two-family
identity to $e_h\circ W$ and transposing the composition give
$e^\vee\rho=\rho e$. In the isogeny category write $e=ir$, $ri=1_B$.
Indeed the images of integral multiples of $e$ and $1-e$ add onto
$P$ with finite intersection. The inverse to $i^\vee\rho i$ is
$r\rho^{-1}r^\vee$, by $ir=e$ and the self-adjointness identity.
Choose the abelian representative with $i$ its inclusion and put
$z_B=e_h\circ(i\times1)^*W$. Its map is $ei=i$. Its only spatial
cohomology is primitive of degree $2m-1$, leaving exactly degree
one on $B$ by total degree. This gives the required family and its
incidence isogeny. The identity $I(Y,Y)=y^\vee\rho y$ also proves
independence of the normalized divisor from the choice of family.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm-inc-factor}]
In characteristic zero, and under (HSA) in characteristic $p$, numerical and homological equivalence agree, and the form $(-1)^r\deg(v^2H^{N-2r})$ is positive definite on the primitive algebraic classes of codimension $r$ of every abelian variety of dimension $N$ over $k$ with ample class $H$, for each $\ell$ invertible in $k$ (Section~\ref{sec-inc-hyp}). Apply this to $T\times A$. Numerical and
cohomological primitive spaces of algebraic classes are then
identified. A sufficiently large positive multiple of an ample
rational class is the class of a smooth hyperplane section; scaling
preserves the primitive kernel and multiplies its pairing by a
positive number. For $T\ne0$, take the sole factor $U_1=T$ in the
first part of the theorem. Apply the resulting assertion to the
family of Proposition~\ref{prop-inc-block} to obtain the polarization
on $B$. The zero cases are immediate. The division by two in
\eqref{eq-inc-signed} is in $\NS_\Q$, including in characteristic two.
\end{proof}

\begin{example}[The elliptic sign]\label{ex-inc-sign}
Let $E/k$ be elliptic with origin $0$ and
$\mathcal P=[\Delta_E]-[E\times0]-[0\times E]$ on $E\times E$.
For $m=1$ this family gives $\deg L_{\mathcal P}=1$.
\end{example}
\begin{proof}
The axes have trivial normal line and the normal line to the diagonal
is the tangent bundle of $E$, which is trivial. Each distinct pair
of the three curves meets transversely once. Hence
$\deg\mathcal P^2=-2$. Both axis restrictions of $\mathcal P$ are
trivial. The projection formula of Lemma~\ref{lem-inc-diagonal}
gives $\deg L_{\mathcal P}=-\deg\mathcal P^2/2=1$.
Reversing the sign would give a line bundle of negative degree on $E$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-inc-radical}]
For $\theta$ ample on $T$, let $a=\phi_\theta^{-1}\phi_{L_z}$. The diagonal identity in Lemma~\ref{lem-inc-diagonal} and the trace identity \eqref{eq-inc-trace} hold without any isogeny hypothesis on $a$. Applying the inequalities of Section~\ref{sec-inc-hyp} to $T\times A$ gives $\Tr(x^\dagger a x)\ge0$ for every rational endomorphism $x$ of $T$. For each positive rational $\varepsilon$, left multiplication by $a+\varepsilon$ is positive definite in the Rosati inner product, so $a+\varepsilon$ is invertible. Lemma~\ref{lem-inc-rosati} makes $L_z+\varepsilon\theta$ ample. Taking the limit gives nefness.

Choose an abelian complement $T'$ to $K$ up to isogeny. Under $K\times T'\to T$, the blocks of the symmetric map $\phi_{L_z}$ touching $K$ vanish, by symmetry and the definition of $K$. The block on $T'$ is nondegenerate: any positive-dimensional kernel there would give a positive-dimensional subgroup in $K\cap T'$. Its class is ample by the factor inequality and Lemma~\ref{lem-inc-rosati}, applied on $T'$ to the restricted family. The isogeny $T'\to T/K$ is invertible on rational N\'eron--Severi spaces by pullback (a quasi-inverse composes to multiplication by an integer). Transport the block across this isogeny. Pullback to $K\times T'$ proves the desired equality on $T$. The zero-dimensional quotient is allowed.

If $U$ has dimension $b>0$, the form on the cohomologically primitive algebraic classes of $U\times A$ is positive definite, again by Section~\ref{sec-inc-hyp}. Lemma~\ref{lem-inc-diagonal} therefore identifies vanishing of $\cl(z_f)$ with vanishing of $\deg(f^*L_z\,\theta_U^{b-1})$. For the pullback of an ample class along $U\to T/K$, that degree vanishes exactly when the map is constant. Indeed in the nonconstant case a general member of a very ample multiple restricts to a nonzero effective divisor on the image and pulls back to a nonzero effective divisor on $U$. Its intersection with $\theta_U^{b-1}$ is positive. The degree-zero parameter is immediate. This proves the equivalence.
\end{proof}
\begin{example}[The two signs on an elliptic cube]\label{ex-inc-cube}
Let $A=E^3$, $a_i$ the origin classes, and $h=a_1+a_2+a_3$. With the Poincar\'e divisor $\mathcal P$ on the parameter $E$ times the first factor, the two codimension-two families $\mathcal P(a_2+a_3)$ and $\mathcal P(a_2-a_3)$ have signed incidence lines of degrees $-2$ and $2$ respectively. Their mutual incidence vanishes.
\end{example}
\begin{proof}
By Example~\ref{ex-inc-sign}, $\deg \mathcal P^2=-2$. On the last two factors the squares of $a_2\pm a_3$ are $\pm2a_2a_3$ and their product is zero. Restricting incidence to the diagonal divides these product degrees by two in the signed line. For $\alpha\in H^1(E_1)$ one has $h\alpha=\alpha(a_2+a_3)$ and $h\alpha(a_2-a_3)=0$. This locates the positive degree in the primitive summand.
\end{proof}
\begin{lemma}[Transfer from a curve to its Jacobian]\label{lem-inc-curve}
Let $C/k$ be a smooth projective pointed connected curve of genus
$b>0$, $a:C\to J=J(C)$ its Abel map, and $\theta$ the canonical
principal polarization. Let $A$ be abelian of dimension $2m-1$.
For the class $\xi$ of a rational cycle in $H^1(C)\otimes P_h^{2m-1}(A)(m)$
there is an algebraic $w\in H^1(J)\otimes P_h^{2m-1}(A)(m)$
with $(a\times1)^*w=\xi$. For $H=\theta+h$ one has
\[
 H^bw=0,\qquad
 \int_{J\times A}w^2H^{b-1}=(b-1)!\int_{C\times A}\xi^2 .
\]
In characteristic zero, or under (HSA), the signed right-hand side, with
sign $(-1)^m$, is nonnegative, and is zero exactly when $\xi=0$.
\end{lemma}
\begin{proof}
Jacobian autoduality identifies the symplectic pairing on $H^1(C)$
with that of $\theta$ on $H^1(J)$ via $a^*$
\cite[III, Thm.~6.6 and Summary~6.11]{inc-av}.
Consequently, for $x,y\in H^1(J)$,
\[
 \int_C a^*x\,a^*y=\frac1{(b-1)!}\int_J xy\,\theta^{b-1}.
\]
In a symplectic basis write $\theta$ as the sum of the $b$ paired
wedges: each complementary product of $b-1$ pairs occurs $(b-1)!$
times. Products of degree-one classes span $H^2(J)$, so
$a_*[C]=\theta^{b-1}/(b-1)!$ in cohomology. The projection formula
and the Lefschetz inverse on $J$ now give an algebraic inverse to
$a^*:H^1(J)\to H^1(C)$, namely $(b-1)!(\theta^{b-1})^{-1}a_*$.
Algebraicity of the inverse on the indicated degrees is
\cite[Thm.~5.2]{inc-ku}; the K\"unneth projectors select the
indicated components. Apply the correspondence in the first factor
of $\xi$ to obtain $w$. It preserves spatial primitivity. The degree
argument of Lemma~\ref{lem-inc-diagonal} gives $H^bw=0$ and removes
all $h$ terms from $w^2H^{b-1}$. Apply the curve-class identity
once more. Finally use the positive definiteness of Section~\ref{sec-inc-hyp}
on $J\times A$ and the isomorphism on $H^1$.
\end{proof}

Thus twice the degree of the signed class on a curve in the parameter
variety is a signed intersection on the product of that curve with
$A$. Lemma~\ref{lem-inc-curve} reads it on a Jacobian product.
Theorem~\ref{thm-inc-factor} needs only the smaller fixed list of
products specified in its hypotheses.

\section{Recovering the numerical Hodge form}
We now prove Theorem~\ref{thm-inc-elliptic}. The point of using a
numerical class as input and an actual cycle as output is that the
hypothesis on the family is cohomological. An arbitrary cycle
representing a numerical primitive class need not have primitive
cohomology.

\begin{lemma}[Numerical primitivity and an algebraic lift]\label{lem-inc-numerical}
For an abelian $n$-fold $A$, an ample rational $h$ and $s=n-2r\ge0$,
every $\alpha\in N^r(A)$ killed by $h^{s+1}$ has a representative
$x\in\CH^r(A)_\Q$ with $h^{s+1}\cl(x)=0$. The bilinear form
$(v,w)\mapsto\deg(vwh^s)$ is nondegenerate on that numerical kernel.
\end{lemma}
\begin{proof}
By \cite[Thms.~5.1--5.2]{inc-ku}, the Lefschetz inverses and
projectors on the relevant cohomology groups are induced by
algebraic correspondences. Their identities on the indicated degrees
hold also on numerical cycles of those degrees. Indeed applying a
cohomological identity to an algebraic class gives an identity modulo
homological, hence modulo numerical, equivalence, and
correspondences preserve numerical equivalence by the projection
formula. In particular $h^s:N^r(A)\to N^{n-r}(A)$ is invertible.
The pairing $N^r(A)\times N^{n-r}(A)\to\Q$ has zero radicals by
definition; it is perfect in finite dimension. To see the dimension bound,
choose any finite independent set of numerical classes. Complementary
cycles separate its span, so one can choose equally many of them
with an invertible rational intersection matrix. That matrix factors
over $\Q_\ell$ through $H^{2r}(A)$ and has the same rank there.
Thus the number of independent classes is bounded by the corresponding
Betti number; the complementary group has the same bound by duality.
Thus the displayed form on all of $N^r(A)$ is nondegenerate.

When $r>0$, choose a correspondence $J$ inverse to
$h^{s+2}:H^{2r-2}\to H^{2n-2r+2}$, including the appropriate
twist. For any representative $x_0$ of $\alpha$, set
\[
 x=x_0-hJ h^{s+1}x_0 .
\]
The subtraction changes nothing numerically because $h^{s+1}\alpha=0$.
In cohomology the equality $h^{s+2}J=1$ gives $h^{s+1}[x]=0$.
The same operator $1-hJh^{s+1}$ projects $N^r(A)$ onto its
primitive kernel along $hN^{r-1}(A)$: it is the identity on the
kernel and vanishes on $hN^{r-1}$ by $Jh^{s+2}=1$. The two summands
are orthogonal, since $\deg(vhwh^s)=\deg((h^{s+1}v)w)$.
Nondegeneracy on the whole space therefore gives nondegeneracy
on the kernel. If $r=0$, every class is primitive by dimension and
there is no complementary summand. Its form is nondegenerate since
$\deg h^n>0$, with $\deg 1=1$ on a point.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-inc-elliptic}]
Under (i), apply \eqref{eq-inc-local} with $U_1=T$: the product
$T\times X$ is abelian, and $m\le\dim(T\times X)/2$ when $\dim T>0$.
Theorem~\ref{thm-inc-factor} gives (ii); the zero-dimensional case is
vacuous. Restricting to $E$ gives (iii).

Assume (iii). Given $A,h,r$ from (i) and $\alpha$ numerically
primitive, choose $x$ by Lemma~\ref{lem-inc-numerical}. Put
$s=n-2r$, $N=n-r$ and $D=E^s$. Choose an ample rational class $b$
on $D$. For $s=0$ use a point with $b^0=1$, omitting its divisor
from products of polarizations. The variety $V=A\times D$ has
dimension $2N$. On it form the codimension-$N$ cycle
\begin{equation}\label{eq-inc-suspension}
 w=\sum_{j=0}^s(-1)^j(h^j x)\boxtimes b^{s-j}.
\end{equation}
Multiplying by $h+b$ cancels adjacent terms. One endpoint contains
$b^{s+1}=0$ and the other contains $h^{s+1}[x]=0$, so
$(h+b)[w]=0$. In the square of $w$ a pair of indices $j,j'$
contributes to the degree only if $j+j'=s$, by dimension on $D$.
There are $s+1$ such ordered pairs and each has sign $(-1)^s$.
It follows that
\begin{equation}\label{eq-inc-squared}
 \deg(w^2)=(-1)^s(s+1)\deg_D(b^s)\deg_A(\alpha^2h^s).
\end{equation}

Take another copy $E_1$ of $E$ and let $X=E_1\times V$,
with ample class $H=[0]+h+b$. Its dimension is $2N+1$.
Use the fixed parameter $E$ and put
$z=\mathcal P\boxtimes w$ on $E\times E_1\times V$, with
$\mathcal P$ from Example~\ref{ex-inc-sign}. Its codimension is
$m=N+1$. The normalized divisor has class of bidegree $(1,1)$
on the elliptic factors; $[0]$ kills $H^1(E_1)$ and $h+b$ kills
$[w]$. Hence $z$ is mixed primitive for $H$. The diagonal
projection formula and $\deg\mathcal P^2=-2$ give
\begin{align}
 \deg L_z
 &=\tfrac{(-1)^{N+1}}2\deg(\mathcal P^2)\deg(w^2)\notag\\
 &=(s+1)\deg_D(b^s)\,(-1)^r\deg_A(\alpha^2h^s).
 \label{eq-inc-signed-degree}
\end{align}
Here $N+s=r+2s$; the parity is also valid in characteristic two
since these are ordinary rational intersection numbers.

If the signed numerical square on the right were negative, $L_z$
would have nonzero degree. By Lemma~\ref{lem-inc-diagonal} its
mixed map is then nonzero and hence a rational isogeny between
elliptic curves. Assertion (iii) would force $L_z$ ample, a
contradiction. The signed form is therefore nonnegative. Its
associated bilinear form is nondegenerate by
Lemma~\ref{lem-inc-numerical}. If a nonzero rational $v$ had square
zero, choose $w'$ with nonzero pairing against $v$. For one sign of
a sufficiently small rational $t$, the square of $v+tw'$ would be
negative. This proves rational positive definiteness, and likewise
positivity after real extension: semidefiniteness extends by
density and the nonsingular Gram matrix remains nonsingular.
We have proved (i). It has no coefficient prime in its formulation,
so its implication to (ii) works for each allowable prime.
\end{proof}

\begin{proposition}[A test on a general even-dimensional variety]\label{prop-inc-even-test}
Let $V/k$ be smooth projective connected of dimension $2r$, let
$h$ be ample and let $u\in\CH^r(V)_\Q$ be cohomologically primitive
for $h$ and numerically nonzero. Put $X=E_1\times V$ for an elliptic
curve $E_1$, with ample class $[0]+h$. Suppose $X$ has an algebraic
projector onto its primitive middle cohomology, zero in other
degrees, and that the normalized signed incidence class on the
corresponding summand of $P^{r+1}(X)$ is ample. Then
$(-1)^r\deg_V(u^2)>0$.
\end{proposition}
\begin{proof}
Use a copy $E$ of $E_1$ as parameter, and the family
$\mathcal P\boxtimes u$. Its middle spatial class is primitive
as in the proof of Theorem~\ref{thm-inc-elliptic}. It induces a
map into the primitive summand: applying the spatial projector
leaves its mixed component unchanged, and the mixed-divisor
detection proof in Proposition~\ref{prop-inc-block} applies to
this $X$ as well. To see this map is nonzero, choose a cycle
$v\in\CH^r(V)_\Q$ with $\deg(uv)\ne0$. Testing with
$\mathcal P\boxtimes v$ gives a mixed divisor on $E\times E$
whose diagonal has degree $-2\deg(uv)$, by the same projection
formula. Therefore the first family cannot vanish in the incidence
quotient. Its map from $E$ has finite kernel; pulling back the
assumed ample class gives positive degree. By the two-family
identity in Proposition~\ref{prop-inc-block} and
Example~\ref{ex-inc-sign}, this degree is $(-1)^r\deg(u^2)$.
There is no inference for a class that is numerically zero.
\end{proof}

\section{The dimension of the algebraic representative}\label{sec-integral-dimension}
This section bounds the representative by separating the two irreducible pieces of the generic third cohomology. Lemmas~\ref{lem-integral-monodromy}, \ref{lem-integral-primitive}, \ref{lem-integral-translation} and \ref{lem-integral-twotorsion} are Lemmas~2.1, 2.2, 3.1 and~4.1 of \cite{inc-integral}, stated there for $p=5$, with the same proofs; in Proposition~\ref{prop-integral-dimension} the ordinary point comes from \cite{inc-agp} instead of the explicit curve $y^2=x^7-x$ over $\F_5$ used there.

Fix an odd prime $\ell\ne p$. Write $V=H^1(A_k,\Q_\ell)$. All cohomology below is \(\ell\)-adic, with Tate twists displayed. The canonical theta divisor gives a symplectic form and a Lefschetz map $L:V\to H^3(A_k,\Q_\ell(1))$.

\begin{lemma}[Monodromy of the coefficient family]\label{lem-integral-monodromy}
The connected geometric Zariski monodromy on $V$ is $\Sp_6$. The same is true after replacing the coefficient function field by a finite extension or by its perfect closure.
\end{lemma}
\begin{proof}
Let $S$ be the open subscheme of affine seven-space parametrizing squarefree monic septics over $\F_p$. Achter--Pries prove full symplectic monodromy for the hyperelliptic moduli stack at every odd $\ell\ne p$ \cite[Theorem~3.4 and Corollary~3.5, pp.~13--14]{AchterPriesIntegral}. Marking one of the eight Weierstrass points gives a finite \'etale cover of this stack. Its monodromy image has finite index, so it has the same connected Zariski closure.

The marked stack is presented by $[S/G]$, where
\[
 G=\{(b,a,c):a,c\ne0,\ c^2=a^7\}\simeq\Ga\rtimes\Gm.
\]
Indeed, locally a coordinate puts the marked branch point at infinity; an anti-invariant coordinate for the double cover then gives a monic septic equation. The changes preserving this form are the affine changes in $x$ and the scaling in $y$ described by $G$. The multiplicative factor is parametrized by $(a,c)=(s^2,s^7)$, with inverse $s=c/a^3$. Thus $G$ is connected. The atlas $S\to[S/G]$ has geometrically connected fibers and induces a surjection on geometric fundamental groups: pulling a connected finite \'etale cover back along this smooth surjection leaves it connected. This transfers the connected monodromy group to $S$.

A finite separable extension restricts a Galois representation to a finite-index subgroup and hence leaves its connected Zariski closure unchanged. Purely inseparable extension does not change the absolute Galois group \cite[Tag~04DZ]{StacksIntegral}. These observations give the two stated invariances and apply to $K$.
\end{proof}

\begin{lemma}[The primitive symplectic summand]\label{lem-integral-primitive}
For a six-dimensional symplectic vector space $V$ over $\Q_\ell$,
\[
                   \bigwedge^3V=L V\oplus P,
                   \qquad \dim L V=6,\quad\dim P=14,
\]
as representations of $\Sp(V)$. Both summands are irreducible and nonisomorphic. The decomposition is preserved by symplectic similitudes, with the corresponding Tate twists when used in cohomology.
\end{lemma}
\begin{proof}
Choose a symplectic basis $e_i,f_i$, $1\le i\le3$, and put $\omega=\sum_i e_i\wedge f_i$. The map $L$ is wedge product with $\omega$, and contraction $c:\bigwedge^3V\to V$ satisfies $cL=2$. Hence $P=\ker c$ is a complementary space of dimension fourteen. The definitions by wedge and contraction also prove preservation by similitudes.

Here is an explicit irreducibility check in the form needed. The split diagonal torus has eight weights $\pm\epsilon_1\pm\epsilon_2\pm\epsilon_3$ on $P$, represented by wedges choosing one basis vector from each pair, and six weights $\pm\epsilon_i$, represented by
\[
              v_i\wedge(e_j\wedge f_j-e_h\wedge f_h),
              \qquad\{i,j,h\}=\{1,2,3\}.
\]
Here $v_i$ is $e_i$ or $f_i$. Every weight space has dimension one. Symplectic permutations act transitively on each of the two sets of weights. The root operator given by $N(e_2)=e_3$ and $N(f_3)=-f_2$, with other basis vectors sent to zero, takes $e_1\wedge e_2\wedge f_3$ to a nonzero vector of the second type. The opposite root operator takes that vector back with a nonzero coefficient. A nonzero invariant subspace contains a torus weight vector, and these operations therefore force it to contain every weight space of $P$. This proves irreducibility. The standard representation $LV\simeq V$ is irreducible as well, and the dimensions distinguish the two.
\end{proof}

\begin{proposition}[A bound for the representative]\label{prop-integral-dimension}
For $A/K$ in \eqref{eq-integral-curve}, one has $\dim\Ab^2(A/K)\le3$.
\end{proposition}
\begin{proof}
An integral miniversal cycle on $B\times A$ induces multiplication by some nonzero integer $r$ on $B$ \cite[Lemma~4.7, pp.~104--105; Proposition~5.1, p.~110]{ACMVRegularIntegral}. Choose an odd prime $\ell\ne p$ not dividing $r$. The corresponding realization is an injection
\begin{equation}\label{eq-integral-tate}
                  V_\ell B\lhook\joinrel\longrightarrow H^3(A_k,\Q_\ell(2))
\end{equation}
by \cite[\S8.1 and Proposition~8.2, pp.~119--120]{ACMVRegularIntegral}. Here $V_\ell B=T_\ell B\otimes\Q_\ell$. This is a chosen miniversal-cycle injection; no assertion about all torsion primes is used. Dualizing by Poincar\'e duality gives a Galois-equivariant surjection
\begin{equation}\label{eq-integral-quotient}
                     H^3(A_k,\Q_\ell(1))\twoheadrightarrow H^1(B_k,\Q_\ell).
\end{equation}
The exterior-algebra description of abelian cohomology \cite[Theorem~15.1]{MilneAVIntegral}, Lemma~\ref{lem-integral-monodromy}, and Lemma~\ref{lem-integral-primitive} show that this quotient is a sum of some of the two irreducible summands $LV$ and $P(1)$.

We show that $P(1)$ cannot occur. The variety $B$, its miniversal cycle and the cycle-induced cohomology map descend to a finite stage of the perfect closure of $F$. They spread over a nonempty open of a finite Frobenius pullback of $S$, after shrinking so that $B$ is an abelian scheme. Compatibility of the Bloch realization with correspondences \cite[Proposition~A.23, author pp.~40--41]{ACMVBlochIntegral} identifies \eqref{eq-integral-tate} with the cohomological action of this cycle; equivalently, it is the map from $H^{2\dim B-1}(B,\Q_\ell(\dim B))$ induced by the cycle. Consequently \eqref{eq-integral-quotient} spreads as a morphism of lisse sheaves. The Lefschetz and primitive decomposition spreads as a decomposition of lisse sheaves as well. If $P(1)$ survives in the generic quotient, the restriction of the quotient map to $P(1)$ is injective there by irreducibility. Its rank is locally constant, so this restriction is injective on every fiber.

The ordinary locus in the space of squarefree monic septics is nonempty for every odd $p$. Indeed Achter, Glass and Pries \cite[Corollary 1.1(ii)]{inc-agp} give a smooth ordinary hyperelliptic curve of genus three over $\overline{\F}_p$. Mark a branch point, move it to infinity, and scale to make its equation monic. Ordinarity is open in a family of abelian varieties (equivalently the Hasse--Witt determinant is nonzero). The coefficient space is an open in affine space, hence irreducible. The ordinary open therefore meets every nonempty open used to spread the sheaves. The same holds after finite Frobenius pullback.

Choose a closed ordinary point where all data have spread, with residue field $\F_q$. At this point, $H^1(A)$ has three Frobenius slopes zero and three slopes one. Thus $H^3(A)(1)$ has a slope $-1$ and a slope $2$, each with multiplicity one. The Lefschetz copy of $H^1(A)$ has only slopes zero and one. Both exceptional slopes therefore belong to $P(1)$. More explicitly, if $\alpha_1,\alpha_2,\alpha_3$ are the three unit-root eigenvalues, then $P(1)$ contains
\[
                             \alpha_1\alpha_2\alpha_3/q,
\]
which has negative $p$-adic valuation. If $P(1)$ survived in \eqref{eq-integral-quotient}, this number would be a Frobenius eigenvalue on the specialized abelian variety $B$. That is impossible: its Frobenius characteristic polynomial is monic with integer coefficients \cite[Theorem~19.1(a), pp.~40--41]{MilneAVIntegral}. Hence the quotient has dimension at most six, and $\dim B\le3$.
\end{proof}

\paragraph{The dimension bound under the incidence identity.}
For the main theorem alone, the hypothesis \eqref{eq-integral-compatibility} also supplies the cohomological injection directly. Let $\Gamma$ be a normalized miniversal family on $B_k\times A_k$, inducing $[r]$. Its incidence is then $r^2\rho$, an isogeny. The K\"unneth component of $[\Gamma]$ defines a cylinder map
\[
                   c_\Gamma:V_\ell B\longrightarrow H^3(A_k,\Q_\ell(2)).
\]
The pairing attached to its incidence divisor is the pullback of cup product along $c_\Gamma$; this follows from \eqref{eq-integral-incidence} and the projection formula, and is recorded in \cite[\S12.3.1, diagram~(12.3)]{ACMVDiagonalIntegral}. Since that pairing is nondegenerate, $c_\Gamma$ is injective. The cycle and a polarization descend to a finite extension of a finite purely inseparable stage of $F$. After spreading there, Lemmas~\ref{lem-integral-monodromy} and~\ref{lem-integral-primitive} and the same ordinary specialization prove $\dim B\le3$. This alternative uses the proposed compatibility to obtain exactly the dimension bound needed for the contradiction; Proposition~\ref{prop-integral-dimension} gives the unconditional bound.

\section{The integral translation family}
This section computes the incidence divisor in the Chow group, so that its factor two is fixed before any cohomological realization.

Embed $C$ in $A$ by $j(P)=[P-\infty]$, and write $D=j(C)$. The hyperelliptic involution gives $-D=D$. Let $\Theta=W_2$ be the image of $C^{(2)}$ under addition, with base point $2\infty$. It is a symmetric theta divisor, and $\lambda_A=\lambda_\Theta$ is the canonical principal polarization \cite[Theorem~5.1; \S6, especially Summary~6.11]{MilneJacIntegral}.

\begin{lemma}[Doubled incidence]\label{lem-integral-translation}
The $K$-defined integral family
\[
                         Z_t=[D+t]-[D]
\]
induces a $K$-homomorphism $u:A\to B$ and has incidence homomorphism
\begin{equation}\label{eq-integral-factor-two}
                              I_Z=-2\lambda_A.
\end{equation}
\end{lemma}
\begin{proof}
The cycle is $[\{(t,x):x-t\in D\}]-p_2^*[D]$ on $A\times A$. It is normalized at zero and defined over $K$, so regularity and the ground-field universal property give the stated $K$-homomorphism.

Write $*$ for the Pontryagin product of cycles, that is, exterior product followed by pushforward under addition. The addition map $C\times C\to\Theta$ has generic degree two: $C^{(2)}\to W_2$ is birational, while ordering a generic pair has degree two \cite[Theorem~5.1 and Corollary~5.5]{MilneJacIntegral}. Hence
\begin{equation}\label{eq-integral-pontryagin}
                            [D]*[-D]=[D]*[D]=2[\Theta].
\end{equation}

For parameters $t,s$, intersection of the unnormalized translating curves is described by $t+P=s+Q$, with $P,Q\in D$. The automorphism
\[
                (t,s,x)\longmapsto(x-t,x-s,x)
\]
of $A^3$ takes the two incidence conditions to $D\times A\times A$ and $A\times D\times A$. Their intersection is $D\times D\times A$, smooth of the expected dimension five and with multiplicity one. This also treats the diagonal $t=s$. Put $d(t,s)=s-t$. Pushing this incidence locus to the parameter product is flat pullback by $d$ of the difference-map pushforward of $D\times D$. Thus \eqref{eq-integral-pontryagin} gives the divisor class $2d^*[\Theta]$.

Subtracting the constant curve in each parameter removes the two restrictions to the axes. Classes pulled back from the individual parameter factors do not affect the induced homomorphism. Consequently the normalized class is
\[
             2\bigl(d^*[\Theta]-p_1^*[\Theta]-p_2^*[\Theta]\bigr)
\]
as a divisor correspondence. Restriction to $\{t\}\times A$ gives
$t_{-t}^*\mathcal O(\Theta)^2\otimes\mathcal O(\Theta)^{-2}$, so its homomorphism is $-2\lambda_A$, proving \eqref{eq-integral-factor-two}.
\end{proof}

\section{The Galois obstruction and proof of the theorem}\label{sec-integral-proof}
This section uses the original field $K$ to rule out the degree forced by compatibility.

\begin{lemma}[Irreducible two-torsion]\label{lem-integral-twotorsion}
The Galois action on $A[2](k)$ factors through the generic permutation group $S_7$, and
\[
 A[2](k)\simeq\F_2^7/\langle(1,\ldots,1)\rangle
       \simeq\{(x_1,\ldots,x_7)\in\F_2^7:\textstyle\sum_i x_i=0\}.
\]
This six-dimensional $S_7$-module is irreducible.
\end{lemma}
\begin{proof}
Start with seven independent roots $r_1,\ldots,r_7$. Their elementary symmetric functions generate the invariant subfield of $\F_p(r_1,\ldots,r_7)$ under $S_7$ and are algebraically independent. This realizes the splitting field of the generic septic with Galois group $S_7$. Perfecting the coefficient field leaves this finite separable Galois group unchanged.

Let $W_i=(r_i,0)$. The divisor of $x-r_i$ is $2W_i-2\infty$, so $[W_i-\infty]\in A[2]$. The divisor of $y$ gives their sum as a relation. There are no other relations over $\F_2$. Indeed, a relation on a subset $I$ would make $\prod_{i\in I}(x-r_i)$ a square in $k(C)$, since its divisor would be twice a principal divisor. An element $a+by$ of $k(C)$ whose square lies in $k(x)$ has $ab=0$, because the characteristic is not two. If the product is a square in $k(x)$, valuation parity at the finite branch points forces $I$ to be empty. If it is $y^2$ times a square in $k(x)$, valuation parity forces $I$ to be the full set. These seven classes therefore span a six-dimensional subspace. Since $A[2]$ has dimension six over $\F_2$, they give all of it.

Because seven is odd, each class modulo the all-ones vector has a unique even-sum representative. This proves the second displayed identification equivariantly. For irreducibility, take a nonzero vector in a nonzero invariant subspace of the even-sum module. It has both a zero coordinate and a one coordinate. Subtracting its image under the transposition of such a pair produces a vector supported on exactly those two positions. Permutations give all vectors of support two, and those span the even-sum module. The invariant subspace is therefore the whole module.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-integral-incidence}]
Suppose that $\rho$ exists. Apply its compatibility to the integral translation family in Lemma~\ref{lem-integral-translation}. Then
\begin{equation}\label{eq-integral-main-isogeny}
                         u_k^\vee\rho u_k=-2\lambda_A.
\end{equation}
The right-hand side is an isogeny. Thus $u$ has finite kernel, so $\dim B\ge\dim A=3$. Proposition~\ref{prop-integral-dimension} gives the reverse inequality. Hence $u:A\to B$ is an isogeny.

An isogeny and its dual have the same degree, and multiplication by $n$ on a $g$-dimensional abelian variety has degree $n^{2g}$ \cite[Proposition~8.1, Theorem~8.2 and Theorem~11.1, pp.~12--13, 18]{MilneAVIntegral}. Taking degrees in \eqref{eq-integral-main-isogeny} gives
\[
                         (\deg u)^2=\deg[-2]_A=2^6,
                         \qquad\deg u=8.
\]
Moreover, \eqref{eq-integral-main-isogeny} puts $\ker u_k$ inside $A[2]_k$. Since $u$ is defined over $K$ and $p\nmid8$, its kernel is an \'etale $K$-subgroup scheme whose geometric points form a three-dimensional Galois-stable $\F_2$-subspace of $A[2](k)$. Lemma~\ref{lem-integral-twotorsion} excludes such a subspace. This is the required contradiction.

No descent of $\rho$ is required here. The morphism carrying the forbidden kernel is $u$, whose ground-field definition was established before the hypothetical isomorphism was introduced.
\end{proof}

\section{Integral incidence in every characteristic}

The possible connected subgroup of order eight in characteristic two is bypassed by changing the polarization type and testing elementary divisors at odd primes. This also gives an unbounded obstruction to integral compatibility at a prescribed finite set of primes.

\begin{theorem}\label{thm-incidence-prescribed-degree}
Let $p$ be any prime and $d>1$ a squarefree odd integer prime to $p$. There is an ordinary abelian threefold $A$ over an algebraically closed field of characteristic $p$ such that $B=\Ab^2(A)$ is three-dimensional, $\operatorname{End}(B)=\Z$, and every nonzero geometric homomorphism $B\to B^\vee$ is an isogeny of degree divisible by $d^2$. In particular $B$ and $B^\vee$ are not isomorphic. For each prime $l\mid d$ the degree of a generator of $\operatorname{Hom}(B,B^\vee)$ has valuation either two or four. If $\rho:B\to B^\vee$ satisfies \eqref{eq-integral-compatibility} for every integral normalized family, then $v_l(\deg\rho)=4$ for every $l\mid d$. In particular the proposed exact incidence autoduality fails in characteristic two. One may take $A$ isogenous of degree $d$ to the geometric generic principally polarized abelian threefold with prime-to-$pd$ full level.
\end{theorem}

\begin{proof}
Choose a level $N\ge3$ prime to $pd$, and a finite field of characteristic $p$ containing the $N$th roots of unity. Work on the ordinary locus of the fine moduli scheme of principally polarized abelian threefolds with symplectic level $N$. It is nonempty since it contains a product of ordinary elliptic curves. We use its geometric generic point on an irreducible component where the prime-to-$p$ monodromy is the principal congruence subgroup of level $N$ in $\prod_{l\ne p}\Sp_6(\Z_l)$. This is Chai's Proposition~4.5.4 \cite{inc-chai-mono}: take the union of the components in one orbit for prime-to-$p$ Hecke correspondences. This is smooth and locally closed, the correspondences act transitively on its components, and its generic points are ordinary. The proposition gives the full stated monodromy and irreducibility. A finite constant extension defines the resulting component. In particular the integral monodromy on the factors at $l\mid d$ is their \emph{full product}; knowing only the connected rational monodromy would not suffice.

Let $J$ be the universal threefold at the function field. Choose a cyclic subgroup $H\subset J[d]$ of order $d$, and pass to the function field parametrizing this subgroup, followed by its perfect closure $K$. The finite cover corresponds to the stabilizer of $H$; in particular no basis for $H$ has to be chosen. The dual of the quotient isogeny and the principal polarization supply an isogeny
\[
                        f:A=(J/H)^\vee\longrightarrow J^\vee\simeq J
\]
of degree $d$. For $l\mid d$ choose a symplectic basis so that $H[l]$ is a line in the last pair. The injection $T_l A\hookrightarrow T_lJ$ induced by $f$ is the full lattice on the first four basis vectors $U$ and an index-$l$ lattice on the remaining two-dimensional space $W$. Indeed it is the lattice annihilating $H[l]$ modulo $l$ under the perfect pairing. The stabilizer still contains $\Sp_4(\Z_l)$ acting on $U$ and as the identity on $W$, including the element $(-1_U,1_W)$. This follows from the product assertion above, taking the identity in every other factor at primes dividing $d$. Perfect closure preserves the Galois action.

Let $k=\overline K$ and $B=\Ab^2(A/K)$; separable base change identifies its geometric fibre with $\Ab^2(A_k)$ as before. We have $\dim B\le3$. To check this here, use the miniversal injection \eqref{eq-integral-tate} and its dual for an auxiliary odd coefficient prime not dividing the miniversal degree, $p$, $N$ or $d$. The connected rational monodromy remains $\Sp_6$ after the finite cover and isogeny. Lemma~\ref{lem-integral-primitive} splits the third cohomology into its six- and fourteen-dimensional irreducible summands. Spread the abelian variety and the injection over an open at a finite stage as in Proposition~\ref{prop-integral-dimension}. At a closed point of this ordinary open the fourteen-dimensional summand of $H^3(1)$ contains the product of the three unit roots divided by the residue cardinality, of negative valuation at $p$. It cannot occur in $H^1$ of the specialized abelian variety. Thus the only possible quotient has dimension at most six, giving the bound.

We give the integral family used to test this bound. Let $h$ be the class of the pullback to $A$ of a $K$-defined line bundle inducing twice the principal polarization on $J$: the pullback of the normalized Poincar\'e bundle along $(\id,\lambda_J)$ on $J$ is such a bundle. Its Euler characteristic on $A$ is $8d$ by degree and abelian Riemann--Roch. Put $C=h^2\in\CH^2(A)$, and use the normalized family of its translates $Z_x=[C+x]-[C]$. It is defined over $K$, so its induced homomorphism $u:A\to B$ is also defined there. In the N\'eron--Severi group the Pontryagin product of $C$ with $[-1]^*C$ has class
\[
                           C*[-1]^*C=8\chi(h)\,h .
\]
For clarity this identity may be computed on integral $l$-adic cohomology. In a symplectic volume basis write $h=\sum_{i=1}^3 b_i a_i$ with $a_i=e_i\wedge f_i$. The trace normalizes $a_1a_2a_3$ to one; the elementary divisors have product $\chi(h)$. A term $a_i a_j$ in $h^2$ has coefficient $2b_ib_j$. Under Poincar\'e duality the Pontryagin product is the exterior product in homology: equal index pairs have zero product, and two distinct pairs give the area class of their common index with positive sign. The coefficient of each $a_i$ is $8(b_1b_2b_3)b_i$. Inversion fixes the even class. If necessary one may do this calculation in a rational symplectic basis preserving trace; the formula is independent of the basis. Divisor classes inject into $l$-adic cohomology after tensoring with $\Z_l$ by Kummer. As in Lemma~\ref{lem-integral-translation}, refined intersection followed by flat base change along $(x,y)\mapsto y-x$ supplies the above difference divisor; constant terms come from the individual factors and disappear in the associated homomorphism. Consequently
\[
                           I_Z=-8\chi(h)\lambda_h .
\]
This computation works for the Chow cycle $h^2$ and requires no smooth representative.

In fact $u$ is an isogeny even before any compatible $\rho$ is assumed. The same correspondence $Z$ takes an algebraically trivial codimension-two class $z$ on the spatial $A$ to the divisor class $(\pr_1)_*(Z\cdot\pr_2^*z)$ in $\Pic^0(A)$ of the parameter variety. This is a regular homomorphism: applying the same intersection and pushforward to an algebraic family gives a divisor on its parameter product, hence its Picard morphism after normalization. By universality it factors through a homomorphism $v:B\to A^\vee$. Its composite with $u$ is $I_Z$ or its transpose according to the order of the two parameters; here they agree. This is an isogeny. Thus $u$ has finite kernel, and the preceding dimension bound makes both $u$ and $v$ isogenies and $\dim B=3$.

Identify $V_lA$ and $V_lB$ using $u$, and write $L=T_lA=L_U\oplus L_W$ for the preceding orthogonal decomposition. The lattice $M=u^{-1}T_lB$ contains $L$ and is stable under geometric monodromy because $u$ descends to $K$. The eigenspace projectors of $(-1_U,1_W)$ are integral since $l$ is odd. Thus $M=M_U\oplus M_W$ with $M_U=l^{-a} L_U$ for some $a\ge0$. Indeed, rescale $M_U$ to lie in $L_U$ with nonzero reduction modulo $l$. Its reduction is stable under $\Sp_4(\F_l)$, so it is all of $L_U/lL_U$ by irreducibility. Nakayama's lemma gives the equality of lattices after rescaling.

Set $\lambda_0=f^\vee\lambda_Jf$ of type $(1,1,d)$. Over $k$, vary all cyclic maximal isotropic subgroups $G_i$ in its kernel $(\Z/d)^2$. At $l$ these are all the lines of $l^{-1}L_W/L_W$, and the lines at the other prime factors can be held fixed. Each $f_i:A\to J_i=A/G_i$ has degree $d$ and is the pullback presentation of $\lambda_0$ from a principal polarization on $J_i$ by \cite[Proposition~16.8 and Remark~16.9]{MilneAVIntegral}. This works in characteristic two since the isogeny degree is odd. For the doubled Poincar\'e line $h_i$ on $J_i$ we have $f_i^*h_i=h$ as actual line classes, by functoriality of the rigidified Poincar\'e bundle applied to $\lambda_0$. Use translates of $h_i^2$ to define $u_i:J_i\to B_i=\Ab^2(J_i)$. Pullback and pushforward on cycles induce homomorphisms on their algebraic representatives by regularity and universality. Their composite $f_{i*}f_i^*$ on $B_i$ is multiplication by $d$. Hence $\dim B_i\le\dim B$. The same incidence calculation gives $v_iu_i=-8\chi(h_i)\lambda_{h_i}$, an isogeny whose degree is a power of two. It follows that $u_i$ is an isogeny inducing an isomorphism on $T_l$.

Denote $(V_lf_i)^{-1}T_lJ_i$ by $L_i$. Since $h^2=f_i^*(h_i^2)$, translation commutes with this pullback and $u=f_i^*u_if_i$. In the other direction $f_{i*}u=d\,u_if_i$. Consequently
\[
                      L_i\subset M\subset d^{-1}L_i
                      \qquad\text{for every }i .
\]
Here $L_i/L$ varies over all the lines just described. Those lines span a plane and have zero common intersection. Summing the lower bounds and intersecting the upper bounds therefore gives
\[
               M_W=l^{-1}L_W,\qquad
               L_U\subset M_U\subset l^{-1}L_U,\qquad a\in\{0,1\}.
\]
These auxiliary principal quotients are only used over the geometric field; their Galois stabilizers need not agree.

Every geometric endomorphism of $A$ descends over a finite extension of $K$. On a rational Tate module it centralizes the connected $\Sp_6$, whose centralizer in the standard representation consists of scalars. Faithfulness after tensoring with $\Q_l$ gives $\operatorname{End}^0(A)=\Q$. Since $u$ is an isogeny, $\operatorname{End}^0(B)=\Q$ as well and its integral endomorphism order is $\Z$. In particular $\operatorname{Hom}^0(B,B^\vee)$ is a line, identified on $V_lA$ with the rational multiples $qI_Z$ of the incidence form. The alternating blocks of $I_Z$ on $L_U,L_W$ have respective valuations one and two: $\lambda_h=2\lambda_0$ has valuations zero and one, and $8\chi(h)$ has valuation one. The block valuations of $qI_Z$ on $M_U,M_W$ are consequently
\[
                         v_l(q)+1-2a,\qquad v_l(q).
\]
An actual nonzero homomorphism is an isogeny and both valuations must be nonnegative. They are of opposite parity. A positive valuation on $M_U$ contributes at least four to the valuation of its degree, and a positive valuation on $M_W$ contributes at least two. This proves the asserted simultaneous divisibility and the failure of abstract autoduality. The integral homomorphisms form a lattice in the rational line. Its primitive generator has the least possible valuations subject to the displayed inequalities: at $l\ne p$, a homomorphism inducing a map into $lT_lB^\vee$ vanishes on $B[l]$ and hence factors through multiplication by $l$ on $B$. Thus the generator has degree valuation four if $a=0$ and two if $a=1$. For an incidence-compatible $\rho$ the translate family requires $u^\vee\rho u=I_Z$, so $q=1$. It forces $a=0$ and degree valuation exactly four. This fixes each prescribed local degree, without asserting existence of a compatible integral homomorphism.
\end{proof}

\begin{proposition}\label{prop-incidence-mixed-parity}
Let $e\mid f$ be positive integers prime to the ground characteristic $p$. Take the generic ordinary abelian threefold of polarization type $(1,e,f)$ on a moduli component through the product of three independently varying ordinary elliptic curves, with auxiliary symplectic level $N\ge3$ prime to $2pef$. Over the geometric generic field its codimension-two algebraic representative $B$ has dimension three. If the valuations of $1,e,f$ have mixed parity at a prime $l$, the degree of every nonzero homomorphism $B\to B^\vee$ is divisible by $l^2$. One threefold works for all such primes, including $l=2$ when $p$ is odd.
\end{proposition}
\begin{proof}
The ordinary product with the three indicated polarizations is a point of the required moduli space. This space is smooth in characteristic $p$: with the polarization degree invertible, choosing a maximal isotropic subgroup of its kernel is finite \'etale. If $q:A\to J$ is the quotient with descended principal polarization $\lambda_J$, we have $\lambda_A=q^*\lambda_J$. The kernel of the dual isogeny is a subgroup of $J\simeq J^\vee$ of order $ef$. The quotient of $J$ by that subgroup is $A^\vee$. Dualizing the quotient recovers $q$ and its polarization. Conversely, prescribing the subgroup of the principal variety and the polarization type specifies finite \'etale choices. This describes the chosen chart up to finite \'etale covers of the ordinary principally polarized moduli; the type is locally constant and the auxiliary levels transfer through an isogeny of degree prime to $N$. In particular its connected rational geometric monodromy is $\Sp_6$ by \cite[Proposition 4.5.4]{inc-chai-mono}. 

The $14$-dimensional symplectic constituent cannot be generated by curve correspondences: specialization at an ordinary closed point detects the triple of unit eigenvalues as in Theorem~\ref{thm-incidence-prescribed-degree}. Its dimension argument gives $\dim B=3$, and the integral translation family for the doubled polarization supplies an isogeny from the generic variety $A$ to $B$. This family and the resulting stable lattice use the original moduli field, before choosing the additional subgroup. Geometrically $\End^0(A)=\Q$ since the full connected symplectic monodromy persists after finite extension. Thus every rational homomorphism between $B$ and its dual corresponds to a rational multiple of the given polarization of $A$.

Fix $l$ as stated. The product map from the three ordinary modular curves with level, using the degrees $1,e,f$, lies in the chosen component. Its geometric representation contains $\mathrm{SL}_2(\Z_l)^3$, each factor acting on its own two-dimensional lattice: apply \cite[Proposition 4.5.4]{inc-chai-mono} to each ordinary modular component and vary that elliptic curve only. Write $L_1,L_2,L_3$ for the integral lattices at the product point. Under the rational isogeny identification the lattice $M=T_l B$ is stable under the indicated independent actions. The sign change on one factor gives an integral projector if $l$ is odd. At $l=2$ take the matrix $g$ with minimal polynomial $X^2+X+1$ on the chosen pair, acting trivially elsewhere. The projector is $(2-g-g^2)/3$, integral at two. It follows that $M$ splits in the three pairs. Every invariant lattice on a pair is $l^{-a_i}L_i$ for an integer $a_i$: scale inside $L_i$ with nonzero image modulo $l$, then use the irreducibility of the defining two-dimensional representation of $\mathrm{SL}_2(\mathbf F_l)$ and Nakayama.

For an actual isogeny, corresponding to a rational multiple $q$ of the reference form, the three alternating elementary blocks on $M$ have nonnegative valuations $v_l(q)+v_l(d_i)-2a_i$, where $(d_1,d_2,d_3)=(1,e,f)$. These integers cannot all be zero if the valuations of the $d_i$ have mixed parity. The determinant has valuation at least two. This argument does not require an integral comparison isomorphism from the algebraic representative to its degree-three cohomological realization at $l$.
\end{proof}

\section{The integral incidence form over the complex numbers}

In characteristic zero the algebraic intermediate Jacobian determines the actual integral lattice. This gives a classification in every primitive polarization type on a very general complex threefold.

\begin{theorem}\label{thm-incidence-complex-type}
Let $A$ be a very general complex abelian threefold with primitive polarization $h$ of type $(1,e,f)$, where $e\mid f$. Put $g=\gcd(e,f/e)$. The integral homomorphisms $B=\Ab^2(A)\to B^\vee$ are the multiples of a primitive polarization $\eta$ of type
\[
                           (1,\ f/g^2,\ f/g).
\]
Their nonzero degrees are $m^6 f^4/g^6$, $m\ge1$. The unique homomorphism giving the incidence of all integral families in convention \eqref{eq-integral-compatibility} is $-2g\eta$. In particular $B$ is geometrically isomorphic to its dual exactly in principal type. For type $(1,1,d)$, multiplication by $h$ identifies $\Pic^0(A)$ with $B$ and the exact incidence degree is $2^6d^4$, for every positive integer $d$.
\end{theorem}

\begin{proof}
Write $V=H^1(A,\Q)$ and $Lx=h\wedge x$. By Murre's complex comparison, $B$ is the image of the Abel--Jacobi map on algebraically trivial codimension-two cycles, as an actual subtorus of the Griffiths intermediate Jacobian with its integral period lattice \cite[Theorem~3.4(d), recalling Murre, Theorem~10.3, p.~258]{inc-acmv-dcg}. Thus $H_1(B,\Q)$ embeds in $H^3(A,\Q)(2)$ and has only types $(-1,0),(0,-1)$. The family of cycles $h\cdot P$, parametrized by $P\in\Pic^0(A)$, gives a morphism $b:\Pic^0(A)\to B$. Its lattice map in the intermediate Jacobian is $L$ on $H^1(A,\Z)$, by the integral Poincar\'e divisor and cup product.

For clarity, at a very general point of the Siegel upper half space every rational Hodge subspace in $\bigwedge^3 V$ is invariant under $\Sp(V,h)$. Indeed there are countably many rational subspaces. The condition that one of them is a Hodge subspace is closed real analytic, given by invariance under the Hodge circle. If it holds on an open it holds on the connected domain. Varying the compatible complex structure conjugates the Hodge circle by all real symplectic transformations. These conjugates generate a Zariski-dense subgroup, since their algebraic normal closure has nonzero Lie algebra in the simple symplectic Lie algebra. Equivalently one may remove the proper Hodge loci, defined by the corresponding rational orthogonal projectors for the polarizable variation, by \cite[Theorem~1.1 and Corollary~1.4]{inc-cdk}. The two irreducible factors are $LV$ and the fourteen-dimensional summand in Lemma~\ref{lem-integral-primitive}. The latter contains $\bigwedge^3 H^{1,0}$, which has type $(3,0)$. It cannot occur in $H_1(B,\Q)(-2)$. Hence $b$ has image all of $B$ and the lattice of $B$ is
\[
                     (LV)\cap H^3(A,\Z).
\]
The same Hodge-circle argument on $V$ gives $\operatorname{End}^0(A)=\Q$ and hence $\operatorname{End}^0(B)=\Q$.

Choose integral elementary divisor coordinates and write $h=a_1\wedge b_1+e\,a_2\wedge b_2+f\,a_3\wedge b_3$. Each column of $L$ on a basis vector has support on triples containing that one isolated vector and one complete different pair. Distinct columns have disjoint support. Its two entries have gcd $e$ for each isolated vector of pair one, and gcd one in the other four columns. Saturation therefore divides exactly the first two columns by $e$. In particular $b$ is an isomorphism for $e=1$.

On $H_1(B,\Z)$ the alternating form induced by the cup pairing on $H^3$ gives the integral incidence form, up to the common convention for the sign. To see the compatibility, a family $Z$ on $T\times A$ maps $H_1(T,\Z)$ into $H^3(A,\Z)(2)$ by its $(1,3)$ K\"unneth component. This is the lattice action of its Abel--Jacobi morphism by integration over the parameter loop (the swept cycles are the periods of the normal function). Taking the cup products of the two images and integrating over $A$ is precisely the mixed $(1,1)$ component of the divisor defining $I_Z$, by the projection formula. This also proves compatibility with every normalized family using the same sign. The sign is fixed by translations: if $u$ denotes the family of translates of $h^2$, its map is $\pm2b\lambda_h$. Indeed its mixed K\"unneth component is the derivative of the square under translation, namely twice the product of $h$ and the mixed Poincar\'e divisor, with the sign given by the direction of translation. The calculation of Section~9 gives $I_Z=-8\chi(h)\lambda_h$ and consequently the incidence on $\Pic^0(A)$ is $-2\chi(h)\lambda_h^{-1}$. The latter rational map is negative definite in the polarization convention. It follows by pullback along $b$ that the negative of the integral incidence on $B$ is ample. A homomorphism with the same incidence must agree after pullback by the isogeny $b$, giving uniqueness.

Before saturation, the three symplectic blocks of the positive form have entries $2ef,2f,2e$, obtained by multiplying complementary pairs in $h^2$. Dividing the first two lattice columns by $e$ changes its first block to $2f/e$. Among the entries $(f/e,f,e)$ the gcd is $g$, the gcd of pairwise products is $f$ and the total product is $f^2$. The elementary divisors of the positive form are therefore $2g,2f/g,2f$. Dividing by their gcd gives the asserted primitive polarization: the divided alternating integral form is of type $(1,1)$, hence comes from a line bundle by the integral Lefschetz theorem on the complex abelian variety. Since $\operatorname{Hom}^0(B,B^\vee)$ is a line, this primitive integral form generates all homomorphisms. Its degree is the square of the product of its elementary divisors. Finally $g\le\sqrt f$, so $f/g=1$ holds precisely when $e=f=1$.
\end{proof}

\section{Scope of the conclusions}
The positivity result gives a rational ample class on a canonically determined quotient. Its degree depends on the family. The generic hyperelliptic example excludes an exact integral isomorphism on the universal regular representative; it does not identify the representative as an integral polarized variety. In characteristic two a subgroup scheme of order eight can be connected. The permutation argument concerns \'etale two-torsion. Theorem~\ref{thm-incidence-prescribed-degree} supplies the general characteristic-two counterexample on an ordinary threefold of nonprincipal polarization type, whose representative fails abstract autoduality and has the indicated prescribed divisors in every dual isogeny degree. The corresponding question on the generic principally polarized hyperelliptic Jacobian in characteristic two remains open. In positive characteristic the factor test on a general smooth projective spatial variety still needs the indicated intersection inequalities on its products with abelian varieties.

\section*{Authorship and checks}
The results and proofs of this paper were found and written by GPT-6 Astra (OpenAI), ChatGPT Pro mode, in research runs on Grothendieck's cote~44 in November 2026 and in a run of the same model that wrote the paper on 1 December 2026. A separate instance of the same model reviewed it on 1 December 2026. It first reconstructed the proof of Theorem~\ref{thm-integral-incidence} from the statement alone. It then checked the nef and radical arguments, the trace normalization, the elliptic signs and the elliptic converse, and the lattice and elementary-divisor computations behind Theorems~\ref{thm-incidence-prescribed-degree} and~\ref{thm-incidence-complex-type}. It found one misprint, which was corrected, and recorded no gap. It states that it did not read the proofs of the Hodge conjecture for CM abelian varieties or every antecedent of Saito's representability theorem, did not rederive the Siegel monodromy theorem used in Section~9 or the complex Abel--Jacobi identification used in Section~10, and did not recheck every bibliographic entry. These reviews are by the model that wrote the proofs.

Claude Opus~5.5 (Anthropic) at effort max read the whole paper on 16 December 2026. It recomputed by hand the trace identity \eqref{eq-inc-trace}, the signs in Examples~\ref{ex-inc-sign} and~\ref{ex-inc-cube}, the square \eqref{eq-inc-squared} and the signed degree \eqref{eq-inc-signed-degree}, the dimensions in Lemma~\ref{lem-integral-primitive}, the slopes in Proposition~\ref{prop-integral-dimension}, the degree eight in the proof of Theorem~\ref{thm-integral-incidence}, the Pontryagin coefficient $8\chi(h)$ in the proof of Theorem~\ref{thm-incidence-prescribed-degree}, and the elementary divisors in Theorem~\ref{thm-incidence-complex-type}; it found no fault. It also wrote the title, the abstract and this section; rewrote Section~\ref{sec-inc-hyp}, stating the positive-characteristic input as hypothesis (HSA) with its sources and treating characteristic zero by Lieberman's theorem and the Hodge--Riemann relations, and stating the relation of Theorem~\ref{thm-integral-incidence} to our characteristic-five paper \cite{inc-integral}, which the start of Section~\ref{sec-integral-dimension} details; named the hypothesis where Theorems~\ref{thm-inc-factor} and~\ref{thm-inc-radical}, Lemma~\ref{lem-inc-curve} and their proofs use it; removed the two citations of a text of ours that is not public; and checked every bibliographic entry against Crossref, arXiv or the publisher, and the cited statements of Milne \cite{inc-milne,inc-add}, van Hoften and Sempliner \cite{inc-vhs}, Achter, Glass and Pries \cite{inc-agp}, Milne's course notes and chapters \cite{inc-av,MilneJacIntegral,MilneAVIntegral} and the Stacks Project \cite{inc-stacks,StacksIntegral} against the sources. No other statement or proof was changed.

No human has checked this work, and none of it is formalized. The text is dedicated to the public domain under CC0~1.0.
\begingroup\small\setlength{\bibsep}{1pt}
\endgroup
\end{document}